\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdfauthor={}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\pr}{pr}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\PP}{\mathbb{P}}

\title{Automorphisms of products of complete varieties}
\date{}
\begin{document}
\begin{abstract}
We characterize when every geometric automorphism of a product of
geometrically indecomposable complete varieties is induced by automorphisms
of the individual factors and permutations of isomorphic factors. Under
the same criterion, every isomorphism to another product of geometrically
indecomposable complete varieties is, up to permutation, a product of
isomorphisms between the individual factors.
The criterion gives the full automorphism group
scheme over an arbitrary field. For two geometrically non-isomorphic
factors it applies whenever one is geometrically rationally connected. \end{abstract}
\maketitle

\noindent\textbf{Contributions.}
The question arose in a discussion between Giancarlo Lucchini Arteche
and Ronan Terpereau about extending the theorem of \'Alvaro Liendo
and Lucchini Arteche on products of complete toric varieties~\cite{LLA}
to products of complete rational varieties.
Claude Opus 5.5 (Anthropic) and GPT-6.2 Astra (OpenAI) generated most
of the mathematical arguments and wrote most of the manuscript.
Lucchini Arteche and Terpereau checked the proofs and understand the
arguments presented here.

\section{Introduction}
Let $k$ be a field, fix an algebraic closure $\overline{k}$, and write
$\bar X=X_{\overline{k}}$ for the base change of a $k$-variety $X$.
By a variety over a field $k$ we mean a geometrically integral separated
scheme of finite type over $k$. A variety is complete if its structure
morphism to $\Spec k$ is proper.

A positive-dimensional variety is
\emph{indecomposable} if it has no decomposition into a direct product of two varieties of
positive dimension. 
Let $X$ and $Y$ be complete $k$-varieties such that $\bar X$ and
$\bar Y$ are positive-dimensional, indecomposable, and non-isomorphic.
If at least one of $\bar X$ and $\bar Y$ is rationally connected, every automorphism of $X\times_k Y$ is a product of automorphisms of $X$
and $Y$ (Corollary~\ref{cor:intro}).

In general, one factor can parametrize a nonconstant family of
automorphisms of the other. For example, a nonzero homomorphism
$u:E\to E'$ between non-isomorphic elliptic curves gives the
automorphism $(x,y)\mapsto(x,y+u(x))$ of $E\times E'$. Our main
theorem characterizes when every geometric automorphism of a
product of indecomposable complete varieties preserves the factors
up to permutation. Under the same criterion, any isomorphism to
another product of geometrically indecomposable factors is, up to
permutation, a product of isomorphisms between the individual factors.

For a complete $\overline{k}$-variety $V$, put
$G_V=(\Aut_{V/\overline{k}}^{0})_{\mathrm{red}}$. The automorphism scheme is locally
of finite type by Matsumura--Oort \cite[Thm.~3.7]{MO}, and $G_V$ is a
smooth connected algebraic group. The following condition concerns
ordinary morphisms of $\overline{k}$-varieties, with no equivariance assumed:
\begin{equation}\tag{C}\label{eq:cross}
 \text{For every }i\ne j,\quad
 \text{every morphism }\bar X_i\longrightarrow G_{\bar X_j}
 \text{ is constant.}
\end{equation}

\begin{theorem}[Rigidity of product decompositions]\label{thm:criterion}
	Let $Z=\prod_{i=1}^n X_i$, where each $X_i$ is a complete $k$-variety
	and each $\bar X_i$ is positive-dimensional and indecomposable.
	The following are equivalent.
	\begin{enumerate}
		\item Condition \eqref{eq:cross} holds.
		\item Every automorphism of $\bar Z$ is a permutation of the factors
		followed by isomorphisms of the individual factors.
	\end{enumerate}
	
	Under these conditions, let $Y_1,\ldots,Y_r$ be complete $k$-varieties
	such that each $\bar Y_j$ is positive-dimensional and indecomposable.
	For every $k$-isomorphism $f:Z\to\prod_{j=1}^r Y_j$, we have $r=n$, and
	$f$ is uniquely of the form
	\[
	f(x)_j=f_j(x_{\sigma(j)}),\qquad
	f_j:X_{\sigma(j)}\xrightarrow{\ \sim\ }Y_j,
	\]
	where $\sigma$ is a permutation of $\{1,\ldots,n\}$ and the $f_j$
	are $k$-isomorphisms.

In particular, let $P\subset\mathfrak S_n$ be the subgroup of
permutations $\sigma$ with $\bar X_{\sigma(j)}\simeq\bar X_j$ for every
$j$. Then $\Aut_{Z/k}=\bigsqcup_{\sigma\in P}\Aut^{\sigma}_{Z/k}$, where
the open and closed subscheme $\Aut^\sigma_{Z/k}$ represents the functor
$T\mapsto\prod_j\operatorname{Isom}_T(X_{\sigma(j)}\times T,X_j\times T)$.
This gives an exact sequence of $k$-group schemes for the fpqc topology
\[
1\to\textstyle\prod_{i=1}^n\Aut_{X_i/k}\to\Aut_{Z/k}\to P\to1,
\]
where $P$ is viewed as a constant group scheme. Each $\Aut^\sigma_{Z/k}$
is a right torsor under $\prod_i\Aut_{X_i/k}$.
\end{theorem}

Theorem~\ref{thm:criterion} extends the factor-permutation description of Liendo and Lucchini Arteche \cite[Thm.~1]{LLA} to products of complete, geometrically indecomposable, geometrically rationnally connected varieties.

\begin{example}\label{ex:forms}
Let $k=\mathbb R$, and let $C$ be a conic with $C(\mathbb R)=\emptyset$.
Then $Z=\PP^1\times C$ satisfies \eqref{eq:cross}, since every morphism
$\PP^1\to\mathrm{PGL}_2$ is constant, and $P=\mathfrak S_2$. However,
\[
\Aut_{Z/\mathbb R}=\bigl(\Aut_{\PP^1/\mathbb R}\times\Aut_{C/\mathbb R}\bigr)
\sqcup\bigl(\operatorname{Isom}(C,\PP^1)\times\operatorname{Isom}(\PP^1,C)\bigr),
\]
and the second component has no real point. So the extension of
$\mathfrak S_2$ does not split, and every automorphism of $Z$ over
$\mathbb R$ preserves the factors.
\end{example}

\begin{corollary}\label{cor:intro}
Let $X$ and $Y$ be complete $k$-varieties such that $\bar X$ and
$\bar Y$ are positive-dimensional, indecomposable and non-isomorphic.
If either $\bar X$ or $\bar Y$ is rationally connected, then the
natural homomorphism
\[
  \Aut_{X/k}\times_k\Aut_{Y/k}\longrightarrow\Aut_{X\times_kY/k}
\]
is an isomorphism of $k$-group schemes.
\end{corollary}

\section{Proof of the rigidity theorem}\label{sec:proof}

\subsection{Preliminaries}

We first work over $\overline{k}$ and omit bars on the varieties.
We use two rigidity results of Brion. If $W$ is a complete variety,
$T$ is a variety, and a morphism $h:W\times T\to V$ contracts
$W\times\{t_0\}$ for some $t_0\in T(\overline{k})$, then $h$ factors through $T$
\cite[\S4.4, Lem.~4]{Semigroups}. Indeed, the projection
$p:W\times T\to T$ is proper, has a section, and satisfies
$p_*\cO_{W\times T}=\cO_T$, and $W\times T$ is irreducible.
Also, a family of endomorphisms of a complete variety over a connected
scheme of finite type is a family of automorphisms as soon as one
fibre is an automorphism \cite[\S4.4, Lem.~5]{Semigroups}.

The next observation is the elementary case of the description of the
idempotents in a complete algebraic semigroup in
\cite[\S4.3, Rem.~12(iii)]{Semigroups}. We include the coordinate
argument because it identifies the two factors explicitly.
\begin{lemma}\label{lem:operation}
Let $V$ be a complete indecomposable variety. Suppose a morphism
$b:V\times V\to V$ satisfies
\[
 b(v,v)=v,\qquad b(b(u,v),b(s,t))=b(u,t).
\]
Then $b$ is either the first or the second projection.
\end{lemma}
\begin{proof}
Fix $o\in V(\overline{k})$, and give the closed images $P=b(V,o)$ and $Q=b(o,V)$
their reduced structures. Properness makes them complete, and both are
integral. The map $v\mapsto(b(v,o),b(o,v))$ is an isomorphism $V\to
P\times Q$ with inverse $(a,c)\mapsto b(a,c)$. Indeed the composite on
$V$ sends $v$ to $b(b(v,o),b(o,v))=v$. In the other direction, for
$a=b(u,o)$ and $c=b(o,t)$, one has $b(a,c)=b(u,t)$, whose two images are
$a$ and $c$ (recall that $b(o,o)=o$). These identities on closed points suffice since the domains
are reduced and the targets separated. 
Under the isomorphism $V\simeq P\times Q$, the morphism $b$ is given by
$  b\bigl((p,q),(p',q')\bigr)=(p,q')$.
Since $V$ is indecomposable, one of $P$ and $Q$ is a point.
If $Q$ is a point, this formula gives $b(v,w)=v$.
If $P$ is a point, it gives $b(v,w)=w$.
\end{proof}

\subsection{The geometric assertions}
We first prove the assertions of Theorem~\ref{thm:criterion}
concerning isomorphisms of products over $\overline{k}$.

Necessity follows from a shear. For $i\ne j$, a nonconstant morphism
$u:X_i\to G_{X_j}$ gives an automorphism which replaces $x_j$ by
$u(x_i)x_j$ and fixes all other coordinates. 
Its inverse uses $u(x_i)^{-1}$. Its $j$th coordinate depends
on $x_j$, since each $u(x_i)$ is an isomorphism, and also on $x_i$, since
distinct automorphisms disagree at some closed point. No permutation
followed by factor isomorphisms has such a coordinate.

For sufficiency let $f:Z\to\prod_{j=1}^rY_j$ be an isomorphism and fix
one output index $j$. Combining the $j$th coordinate of $f(z)$ with the
remaining coordinates of $f(w)$ defines $m_j:Z^2\to Z$ by
\[
 f(m_j(z,w))_\ell=
 \begin{cases} f(z)_j &\ell=j,\\ f(w)_\ell &\ell\ne j.\end{cases}
\]
Thus $m_j(z,z)=z$ and $m_j(m_j(u,v),m_j(s,t))=m_j(u,t)$.

Fix an input index $i$, write $Z=X_i\times W$ with projection $p_i$, and
consider the endomorphisms $x\mapsto p_i m_j((x,w),(x,w'))$ of $X_i$.
They are the identity for $w=w'$. By family rigidity (\cite[\S4.4, Lem.~5]{Semigroups}) they give a morphism
$W^2\to\Aut_{X_i}$, which factors through $G_{X_i}$ since $W^2$ is
connected and reduced and its image meets the identity. Varying a single
factor coordinate of $W^2$ gives a constant map by \eqref{eq:cross}. Any two
closed points of $W^2$ can be joined by changing one coordinate at a
time. Hence the family is identically the identity.

Now view $p_i m_j((x,w),(x',w'))$ as a morphism
$W^2\times X_i^2\to X_i$. At $(x,x')=(o_i,o_i)$, for a fixed
$o_i\in X_i(\overline{k})$, the preceding paragraph says that the whole fibre has
image $o_i$. The first rigidity statement (\cite[\S4.4, Lem.~4]{Semigroups}) makes this morphism independent
of $(w,w')$ everywhere. The resulting operation on $X_i$ satisfies the
identities of Lemma~\ref{lem:operation}, hence selects one of $x,x'$.
For each fixed $j$, let $I_j$ be the set of input indices $i$
for which the operation on $X_i$ is the first projection.
Thus, writing $z=(z_i)_i$ and $w=(w_i)_i$, we have
\[
  p_i m_j(z,w)=
  \begin{cases}
    z_i & \text{if } i\in I_j,\\
    w_i & \text{if } i\notin I_j.
  \end{cases}
\]

Fix $o\in Z(\overline{k})$. The map $z\mapsto m_j(z,o)$ is the
projection onto $\prod_{i\in I_j}X_i$ followed by the closed immersion
that fixes every other coordinate at its value in $o$. After composing
with $f$, the same map is $z\mapsto f(z)_j$ followed by the closed
immersion of $Y_j$ that fixes every other coordinate at its value in
$f(o)$. Both projections are surjective, so $f$ sends the first
closed subvariety isomorphically onto the second. In particular,
\[
  \prod_{i\in I_j}X_i \simeq Y_j.
\]
As $Y_j$ is positive
dimensional and indecomposable, $I_j$ consists of a single index $i(j)$.
Moreover $f(z)_j=f(m_j(z,o))_j$, so $f(z)_j$ depends only on $z_{i(j)}$,
through an isomorphism $X_{i(j)}\simeq Y_j$. No input index can be
missing, since then $f$ would be constant on a positive-dimensional
coordinate slice. Two output indices cannot use the same input index:
their joint image would be the graph of an isomorphism between two
positive-dimensional varieties, contradicting surjectivity. This proves
$r=n$ and gives the asserted permutation. Each output coordinate
determines its unique input index and the corresponding isomorphism.

\subsection{Descent for isomorphisms}
Let $f:Z\to\prod_jY_j$ be a $k$-isomorphism and let $i(j)$
be the input index determined by its geometric factorization.
The two pullbacks of $q_j=\pr_{Y_j}\circ f$ to
$Z\times_{X_{i(j)}}Z$ agree over $\overline{k}$ and hence over $k$.
Since $Z\to X_{i(j)}$ is fpqc, $q_j$ descends to a morphism
$f_j:X_{i(j)}\to Y_j$ \cite[Tag~023Q]{Stacks}. This is an isomorphism
because its base change to $\overline{k}$ is one
\cite[Tag~02L4]{Stacks}.

\subsection{The automorphism group scheme}

Put $H=\prod_i\Aut_{X_i/k}$. Over $\overline{k}$, for each $\sigma\in P$
choose an automorphism $g_\sigma$ of $\bar Z$ inducing $\sigma$.
Composition with $g_\sigma$ identifies $H_{\overline{k}}$ with $\Aut^\sigma_{\bar Z/\bar k}$. By the geometric
part of the proof, the resulting map
\[
  \bigsqcup_{\sigma\in P}H_{\overline{k}}
  \longrightarrow \Aut_{\bar Z/\overline{k}}
\]
is bijective on $\overline{k}$-points. Each projection
$p_i:\bar Z\to\bar X_i$ satisfies $(p_i)_*\cO_{\bar Z}=\cO_{\bar X_i}$.
By Blanchard's lemma \cite[Prop.~4.2.1]{BSU}, the action of
$\Aut^\circ_{\bar Z/\overline{k}}$ descends along each $p_i$. The descended
actions give the inverse to the product homomorphism on neutral
components. Translation by $\overline{k}$-points then shows that the
displayed map is an isomorphism on every connected component.

Over $k$, tuples of factor isomorphisms with a locally constant
permutation form an fpqc sheaf. The isomorphisms and their inverses
glue by \cite[Tag~023Q]{Stacks}, as does the permutation, viewed as
a map to the constant scheme $P$. The product map from this sheaf
to $\Aut_{Z/k}$ becomes the displayed isomorphism over $\overline{k}$,
so it is already an isomorphism over $k$ \cite[Tag~02L4]{Stacks}. Sending an automorphism
to the inverse of its permutation gives a homomorphism to $P$ with
kernel $H$. Over $\overline{k}$, its fibre over $\sigma^{-1}$ is
$g_\sigma H_{\overline{k}}$. Hence each fibre over $k$ is an fpqc
right $H$-torsor, which gives the asserted exact sequence.

\section{Rationally connected factors}\label{sec:criteria}

\begin{proof}[Proof of Corollary~\ref{cor:intro}]
We work over $\overline{k}$ and may assume that $X$ is rationally
connected. Let $u:X\to G_Y$ be a morphism. By Chevalley's theorem
\cite{Conrad}, the quotient $G_Y/(G_Y)_{\mathrm{aff}}$ is an abelian
variety. The composite of $u$ with the quotient map is constant:
two general points of $X$ can be joined by a rational curve, and every
morphism from $\PP^1$ to an abelian variety is constant
\cite[Cor.~3.8]{Milne}. Thus $u$ takes values in a coset of
$(G_Y)_{\mathrm{aff}}$. This coset is affine and $X$ is complete,
so $u$ is constant.

On the other hand, the faithful action of $G_X$ on $X$ identifies $G_X$
with an algebraic subgroup of $\operatorname{Bir}(X)$. Since $X$ is
rationally connected, $G_X$ is affine by \cite[Lem.~2.4.2]{BFT}.
Since $Y$ is complete, every morphism $Y\to G_X$ is constant.
This verifies~\eqref{eq:cross} in both directions. As $\bar X$ and
$\bar Y$ are non-isomorphic, the permutation group in
Theorem~\ref{thm:criterion} is trivial, and the asserted isomorphism
follows from its exact sequence.
\end{proof}


\begin{thebibliography}{EGAIV}
\bibitem[BFT23]{BFT}
J.~Blanc, A.~Fanelli, and R.~Terpereau,
\emph{Connected algebraic groups acting on three-dimensional Mori
fibrations}, Int. Math. Res. Not. IMRN \textbf{2023}, no.~2, 1572--1689.
\href{https://doi.org/10.1093/imrn/rnab293}{doi:10.1093/imrn/rnab293}.
\bibitem[Bri14]{Semigroups} M.~Brion, \emph{On algebraic semigroups and
monoids}, in: Algebraic Monoids, Group Embeddings, and Algebraic
Combinatorics, Fields Inst. Commun. \textbf{71}, 1--54, Springer, 2014.
\bibitem[BSU13]{BSU}
M.~Brion, P.~Samuel, and V.~Uma,
\emph{Lectures on the structure of algebraic groups and geometric applications},
Hindustan Book Agency, 2013.
\bibitem[Con02]{Conrad} B.~Conrad, \emph{A modern proof of Chevalley's theorem
on algebraic groups}, J. Ramanujan Math. Soc. \textbf{17} (2002), 1--18.
\bibitem[LLA22]{LLA} A.~Liendo and G.~Lucchini Arteche, \emph{Automorphisms
of products of toric varieties}, Math. Res. Lett. \textbf{29} (2022), no.~2, 529--540.
\href{https://doi.org/10.4310/MRL.2022.v29.n2.a9}{doi:10.4310/MRL.2022.v29.n2.a9}.
\bibitem[Mil86]{Milne} J.~S.~Milne, \emph{Abelian varieties}, in: Arithmetic
Geometry (Storrs, 1984), Springer, 1986, 103--150.
\bibitem[MO67]{MO} H.~Matsumura and F.~Oort, \emph{Representability of group
functors, and automorphisms of algebraic schemes}, Invent. Math. \textbf{4}
(1967), 1--25.
\bibitem[Stacks]{Stacks} The Stacks Project Authors, \emph{The Stacks
Project}, \url{https://stacks.math.columbia.edu}.
\end{thebibliography}
\end{document}